\documentclass[11pt,a4paper]{article}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[a4paper,textwidth=155mm,textheight=239mm,centering,footskip=12mm]{geometry}
\usepackage{xcolor}
\definecolor{ink}{RGB}{18,67,105}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,
  pdfauthor={Kazuyuki Amano},
  pdftitle={Smaller Exponential-Size Depth-Two Threshold Circuits for Inner Product}]{hyperref}
\newcommand{\IP}{\mathsf{IP2}}
\newcommand{\THR}{\mathsf{THR}}
\newcommand{\ETHR}{\mathsf{ETHR}}
\newcommand{\MAJ}{\mathsf{MAJ}}
\newcommand{\TT}{\THR\circ\THR}
\newcommand{\MT}{\MAJ\circ\THR}
\newcommand{\ii}{\mathrm{i}}
\newcommand{\bits}{\{0,1\}}
\newcommand{\ind}[1]{\left[#1\right]}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\begin{document}
\title{Smaller Exponential-Size Depth-Two\\
Threshold Circuits for Inner Product}
\author{Kazuyuki Amano\thanks{Gunma University, Japan.
     \href{mailto:amano@gunma-u.ac.jp}{\texttt{amano@gunma-u.ac.jp}}}}
\maketitle
\begin{abstract}
\noindent
In this note, we describe constructions of depth-two threshold
circuits for the inner product modulo two function on two
$n$-bit strings.
We obtain $\TT$ circuits of size $O(1.528^n)$ and $\MT$
circuits of size $O(1.633^n)$.
These results improve on the author's earlier upper bounds of
$O(1.682^n)$ and $O(1.899^n)$, respectively (LATA~2020),
as well as on the $O(1.619^n)$ upper bound for $\TT$ circuits
obtained independently by Huang.

Both constructions were proposed by OpenAI's GPT models.
Each construction relies on grouping the input pairs
into blocks of size two.
For $\MT$, we cover the entire input space by XOR translates.
For $\TT$, we use powers of the imaginary unit $\ii$ to
handle even-weight blocks directly, leaving only odd-weight
blocks to be covered.
\end{abstract}

\section{Introduction}

For decades, proving a superpolynomial lower bound on the size
of depth-two threshold circuits ($\TT$ circuits) for an
explicit Boolean function has been a major challenge in circuit
complexity (see, e.g.,~\cite{nisan}).
Quite recently, such a lower bound was reported for the
\emph{Inner Product mod~2} function $\IP_n$.

For $x,y\in\bits^n$, let
\[
  \IP_n(x,y)=\Bigl(\sum_{j=1}^n x_jy_j\Bigr)\bmod 2,
  \qquad H_n(x,y)=(-1)^{\IP_n(x,y)}.
\]
The sign matrix $H_n$ of $\IP_n$ is the
\emph{Walsh--Hadamard matrix} of order $2^n$.

Specifically, a manuscript by Anthropic's AI model
Claude~\cite[Theorem~1.1]{claude} states that every
$\TT$ circuit computing $\IP_n$ has size
$2^{\Omega(n^{1/12})}$, even with arbitrary real weights
in both layers.
More generally, for every fixed $0<\varepsilon<1/2$, the
manuscript reports the same lower bound for circuits that
agree with $\IP_n$ on at least a $(1/2+\varepsilon)$ fraction
of all input pairs.
Whether computing $\IP_n$ exactly requires $\TT$ circuits
of size $2^{\Omega(n)}$ remains open~\cite[Open Problem~6.1]{claude}.
At depth three, $n$ AND gates followed by a linear-size
threshold circuit for parity suffice.

A \emph{threshold gate} ($\THR$) of fan-in $m$ is specified
by real weights $w_1,\ldots,w_m$ and a real threshold $\theta$.
On input $z\in\bits^m$, it outputs $1$ if and only if
\[
  \sum_{i=1}^m w_i z_i \geq \theta.
\]
An \emph{exact threshold gate} ($\ETHR$) outputs $1$ if and
only if the weighted sum of its inputs equals the threshold.
A \emph{majority gate} ($\MAJ$) of fan-in $m$ is a threshold
gate with all weights equal to $1$ and threshold $m/2$.

A $\mathcal C\circ\mathcal D$ circuit consists of a single
$\mathcal C$ gate at the top whose inputs are the outputs
of $\mathcal D$ gates at the bottom.
Throughout this note, the \emph{size} of a depth-two circuit
is the number of gates in its bottom layer.

In earlier work~\cite[Theorems~4 and~5]{lata}, the author
established upper bounds of $O(1.682^n)$ for $\TT$ and
$O(1.899^n)$ for $\MT$.
The author obtained these constructions by using an integer
programming solver to find small circuits for $\IP_4$ and
then extending the resulting representations to arbitrary
input lengths by taking products across blocks.

\paragraph{Our results.}
We improve both upper bounds.
More precisely, we show that $\IP_n$ can be computed by
a $\TT$ circuit of size
$O\bigl(n^2(\sqrt{7/3})^n\bigr)=O(1.528^n)$
(Theorem~\ref{thm:thr}) and by an $\MT$ circuit of size
$O\bigl(n^2(\sqrt{8/3})^n\bigr)=O(1.633^n)$
(Theorem~\ref{thm:maj}).

Both constructions group the input pairs into blocks of
size two and use a probabilistic covering argument.
For the $\MT$ construction, we exploit the equality $a+b=c+d$,
where $(a,b)$ and $(c,d)$ are the two input pairs in a block.
It holds on six of the sixteen possible inputs to the block
and guarantees that the block contributes $+1$ to $H_n$.
This gives a factor of $16/6=8/3$ per block.
For the $\TT$ construction, we handle even-weight blocks
using powers of the imaginary unit and apply the covering
argument only to odd-weight blocks.
Each odd-weight input satisfies three of four possible
equalities, giving a factor of $4/3$ for each such block.
Summing over all possible sets of odd-weight blocks gives
a factor of $1+4/3=7/3$ per block.

Both constructions yield non-uniform circuit families,
with the covers fixed separately for each input length.

\paragraph{Concurrent work.}\hspace{0pt plus 0.4em}%
Huang~\cite{huang} independently improved the author's
earlier upper bound~\cite{lata} on the size of $\TT$
circuits computing $\IP_n$ to $O(\varphi^n)=O(1.619^n)$,
where $\varphi=(1+\sqrt{5})/2=1.61803\ldots$ is the
golden ratio.
Using a simple recurrence, Huang represents $H_n$ as the
sign of an integer linear combination of at most $F_{n+2}$
exact threshold functions, where $F_j$ denotes the $j$th
Fibonacci number.
The construction uses large output weights and does not
improve the upper bound for $\MT$ circuits.

\paragraph{Related work.}
Exponential lower bounds for $\IP_n$ have long been known
when the weights in either layer are restricted to
polynomially bounded integers.
Hajnal et al.~\cite[Theorem~3.6]{hajnal} showed that
$\MT$ circuits computing $\IP_n$ require
$\Omega(2^{(1/3-\varepsilon)n})$ gates for every fixed
$\varepsilon>0$.
Their bound holds even when the output gate is allowed
polynomially bounded integer weights.
Nisan~\cite[Theorem~4]{nisan} also obtained an exponential
lower bound for $\MT$ circuits using communication complexity.

For $\THR\circ\MAJ$ circuits, Forster et al.~\cite[Theorem~6]{fk}
used sign-rank to establish a lower bound of $\Omega(2^{n/2}/n)$
for $\IP_n$.
More generally, their argument gives a lower bound of
$\Omega(2^{n/2}/(nW))$ when the bottom gates have integer
weights of magnitude at most $W$.
The sign-rank of $H_n$, defined as the minimum rank of
a real matrix with the same sign pattern as $H_n$, is
$\Theta(2^{n/2})$~\cite{signrank,forster}.
For $\THR\circ\mathsf{SYM}$ circuits, where $\mathsf{SYM}$
denotes the class of symmetric Boolean functions, the
author~\cite[Section~4]{lata} obtained a lower bound of
$\Omega((1.5-\varepsilon)^n)$ for every fixed
$0<\varepsilon<1/2$.

Another restriction is to require the weighted sum of the
outputs of the bottom gates to equal $\IP_n$ exactly.
For this model, Williams reports a lower bound of
$2^{\Omega(\sqrt n)}$ via Fourier matrix rigidity~\cite{rigidity}
and a lower bound of $2^{\Omega(n)}$ via spiky rank~\cite{spiky}.
An exponential lower bound was also obtained by
Tomar~\cite[Theorem~6.8(a)]{tomar}.

For unrestricted $\TT$ circuits, Kane and
Williams~\cite[Theorem~1.1]{kw} proved the first
superlinear gate lower bound for an explicit Boolean
function.
They showed that computing Andreev's function on $n$ bits
requires $\Omega(n^{3/2}/\log^3 n)$ gates.
Reitwie{\ss}ner~\cite{reit} subsequently improved this
bound to $\Omega(n^{3/2}/\log^2 n)$.
Chen, Tal, and Wang~\cite{ctw} established a superquadratic
lower bound by showing that, for every fixed
$0<\varepsilon<1$, there exists a function in
$\mathsf{E}^{\mathsf{NP}}$ that cannot be computed by
$\TT$ circuits of size $n^{5/2-\varepsilon}$.

As mentioned above, Claude~\cite[Theorem~1.1]{claude}
recently reported a superpolynomial lower bound of
$2^{\Omega(n^{1/12})}$ for $\IP_n$ itself in this
unrestricted model.

\paragraph{Subsequent improvements.}
Since finding the construction in Theorem~\ref{thm:thr},
we have continued to explore ways to improve the upper
bound on the size of $\TT$ circuits computing $\IP_n$.
At the time of writing, our best provisional upper bound
is $O(1.4474^n)$.
The construction underlying this bound was discovered by
GPT-6.3 Astra and has not yet been verified by a human.
A fully AI-generated description of the construction is
available in the GitLab repository~\cite{note}.
We are particularly interested in whether $\IP_n$ can be
computed by $\TT$ circuits of size $O(c^n)$ for some
constant $c<\sqrt{2}$.

\paragraph{Organization of the note.}
Section~\ref{sec:tools} presents two elementary lemmas
used in both constructions.
Sections~\ref{sec:maj} and~\ref{sec:thr} describe our
constructions of $\MT$ and $\TT$ circuits, respectively.

\paragraph{Use of AI.}
Both constructions were proposed by OpenAI's GPT models
Astra~6 and Sol~6.1 in the course of discussions with
the author about efficient depth-two threshold circuits
for $\IP_n$.
GPT also generated the first draft of the manuscript.
The author then revised the draft for readability
and used GPT (Astra~6.3) for a final round of editing
and proofreading.

\section{Two elementary tools}\label{sec:tools}
In this section, we present two elementary lemmas
used in both constructions.
The first provides a way to represent certain functions
as short linear combinations of $\ETHR$ functions.
The second is a standard probabilistic covering lemma.

We write $[P]=1$ if $P$ holds and $[P]=0$ otherwise.
We represent $\IP_n$ by a real-valued function $S$ whose sign agrees
with $H_n$ on every input, i.e., $H_n(x,y)S(x,y)>0$ for all $x,y$.
Thus $\IP_n(x,y)=[S(x,y)<0]$.

\begin{lemma}\label{lem:slices}
Let $E$ be a conjunction of $\ETHR$ functions with integer weights
and thresholds, allowing the empty conjunction $E=1$.
Let $L$ be an integer affine form taking at most $r$ values.
For any real-valued function $f$ on these values,
$Ef(L)$ is a linear combination of at most $r$ $\ETHR$ functions
with integer weights and thresholds.
Each such $\ETHR$ function can be expressed as the difference of two
$\THR$ functions.
\end{lemma}
\begin{proof}
Write $E=\prod_{j=1}^k[A_j=0]$, where $k$ is the number of
$\ETHR$ functions in the conjunction and each $A_j$ is an
integer affine form. Expanding over the values attained by
$L$, we obtain
\[
  Ef(L)=\sum_t f(t)E[L=t].
\]
For each $t$, set $A_0=L-t$. Then $E[L=t]=1$ if and only if
$A_j=0$ for all $j=0,\ldots,k$.

Choose an integer $B\geq2$ such that $|A_j|<B$ on every input
for $j=0,\ldots,k$, and put $A=\sum_{j=0}^k B^j A_j$.
It is easy to see that $A=0$ if and only if
$A_0=\cdots=A_k=0$.
Thus each $E[L=t]$ is a single $\ETHR$ function $[A=0]$
(cf.~\cite[Proposition~6(2)]{hp}).
There are at most $r$ terms in the expansion.
Finally, $[A=0]=[A\geq0]-[A\geq1]$ because $A$ is integer-valued.
\end{proof}

\begin{lemma}\label{lem:cover}
Suppose a random subset of a finite set $X\ne\varnothing$ contains each
point with probability at least $p>0$. Then $X$ can be covered by at most
$\lceil(1+\ln |X|)/p\rceil$ sets from its support.
\end{lemma}
\begin{proof}
Take $k=\lceil(1+\ln |X|)/p\rceil$ independent draws.
The expected number of uncovered points is at most
$|X|(1-p)^k\le |X|e^{-pk}<1$, so some choice covers $X$.
\end{proof}

\section{A majority of threshold gates}\label{sec:maj}

\begin{theorem}\label{thm:maj}
There are $\MT$ circuits for $\IP_n$ of size $O(n^2(8/3)^{n/2})$.
\end{theorem}

We begin with a simple observation that we will use at the
end of the proof.

Suppose that
\[
  S=\sum_{i=1}^Q \varepsilon_i F_i,
\]
where $\varepsilon_i\in\{-1,1\}$ and each $F_i$ is an $\ETHR$
function with integer weights and an integer threshold.
We show that $[S<0]$ can be computed by an $\MT$ circuit of
size $2Q+1$.

Write $F_i=[A_i=0]$ for an integer affine form $A_i$.
As in the proof of Lemma~\ref{lem:slices}, we have $F_i=U_i-V_i$,
where $U_i=[A_i\geq0]$ and $V_i=[A_i\geq1]$ are $\THR$ functions.
For each $i$, we use two bottom gates computing $1-U_i$ and $V_i$
if $\varepsilon_i=1$, and $U_i$ and $1-V_i$ if $\varepsilon_i=-1$.
This is possible since the complement of a $\THR$ function is
also a $\THR$ function.
In either case, the sum of the two outputs is $1-\varepsilon_i F_i$.
The $2Q$ outputs thus sum to $Q-S$.

We add one bottom gate that always outputs $0$ and feed all
$2Q+1$ outputs into a majority gate.
Since $S$ is integer-valued, we have
\[
  Q-S \geq \frac{2Q+1}{2}
  \quad\Longleftrightarrow\quad
  Q-S \geq Q+1
  \quad\Longleftrightarrow\quad
  S<0,
\]
as desired.

\paragraph{Block notation.}
In the proofs of both theorems, we first assume that $n=2m$ and
write $[m]=\{1,\ldots,m\}$. We use the notation
\[
 z_j=(x_{2j-1},y_{2j-1},x_{2j},y_{2j}),\qquad
 h(a,b,c,d)=(-1)^{ab+cd},\qquad
 H_n=\prod_{j=1}^m h(z_j).
\]
For odd $n$, append a pair $(0,0)$ and absorb the constants into the
bottom gates. This costs only a constant factor.

\begin{proof}[Proof of Theorem~\ref{thm:maj}]
Consider the equality $a+b=c+d$. The common sum can be $0,1$ or $2$,
giving $1,4$ or $1$ assignments, respectively. In each case $ab=cd$,
so $h=1$ on all six assignments. Let $E(x,y)$ require this equality
in every block. Its density is $p=(6/16)^m$ and $H_n=1$ on its support.

Translate the input by a uniformly random $(u,v)\in\bits^{2n}$ using
bitwise XOR. Every fixed input lands in the support of $E$ with
probability $p$. Lemma~\ref{lem:cover} gives a family $\mathcal T$
of at most $\lceil(1+2n\ln 2)/p\rceil$ translates covering all inputs.
To recover the sign, use the integer affine form
$L_{u,v}=u\cdot y+v\cdot x+u\cdot v$, where the dot products
are taken over the integers. Expanding the inner product modulo two gives
\[
 H_n(x\oplus u,y\oplus v)=H_n(x,y)(-1)^{L_{u,v}}.
\]
To combine the contributions of the translates in $\mathcal T$, define
\[
 S(x,y)=\sum_{(u,v)\in\mathcal T}
       (-1)^{L_{u,v}} E(x\oplus u,y\oplus v).
\]
Each nonzero summand equals $H_n(x,y)$. Thus $H_n(x,y)S(x,y)$ counts
the translates covering $(x,y)$ and is at least one.

For fixed $(u,v)\in\mathcal T$, each translated bit is either
an input bit or its complement. Hence $E(x\oplus u,y\oplus v)$
is a conjunction of $\ETHR$ functions with integer weights
and thresholds.

Furthermore, since $u\cdot v$ is a constant, we have
\[
  u\cdot v \leq L_{u,v}
  \leq u\cdot v+|u|+|v|,
\]
where $|u|$ and $|v|$ denote the Hamming weights of $u$ and $v$,
respectively. Thus, $L_{u,v}$ takes at most $2n+1$ distinct values.

Applying Lemma~\ref{lem:slices} with $f(t)=(-1)^t$ to each summand
of $S$, we obtain a linear combination of at most
$(2n+1)|\mathcal T|$ $\ETHR$ functions with coefficients $\pm1$.
Applying the conversion at the beginning of this section with
$Q\leq (2n+1)|\mathcal T|$, we obtain an $\MT$ circuit of size at most
\[
  2(2n+1)|\mathcal T|+1
  =O\bigl(n^2(8/3)^m\bigr).\qedhere
\]
\end{proof}

\section{An arbitrary threshold at the output}\label{sec:thr}
\begin{theorem}\label{thm:thr}
There are $\TT$ circuits for $\IP_n$ of size $O(n^2(7/3)^{n/2})$.
\end{theorem}
\begin{proof}
For a block $w=(a,b,c,d)$, put $L(w)=a+b-c-d$ and $\ii=\sqrt{-1}$.
Since $a+b=(a\oplus b)+2ab$, we have
\begin{equation}\label{eq:phase}
 \ii^{L(w)}=h(w)\,\ii^{(a\oplus b)-(c\oplus d)}.
\end{equation}
Thus $\ii^{L(w)}=h(w)$ on the eight even-weight inputs. Call the
eight odd-weight inputs \emph{exceptional}. We can combine the phases
of any number of even blocks by adding their linear forms and taking
the real part once. This rule can fail on exceptional blocks. For example, two
copies of $(1,0,0,0)$ contribute $\ii^2=-1$ even though both block
signs are positive. We will correct the exceptional blocks and use the
phase only on the remaining ones.

\medskip\noindent\textit{Covering the exceptional blocks.}
Let $|w|$ denote Hamming weight. For $r\in[4]$ define
\[
 E_r(w)=\ind{|w|-2w_r=1},\qquad C_r(w)=(-1)^{w_r}E_r(w).
\]
No $E_r$ holds at even weight. At weight one, precisely the three zero
coordinates satisfy $E_r$ and $h(w)=1$. At weight three, precisely
the three one coordinates satisfy $E_r$ and $h(w)=-1$. Thus each
exceptional input has three correct choices of $r$ and one zero contribution.

For $J\subseteq[m]$ of size $k$, choose an index $r_j\in[4]$
independently and uniformly for each $j\in J$. For each fixed tuple of
exceptional inputs on $J$, all the chosen equalities hold with
probability $(3/4)^k$. Lemma~\ref{lem:cover} gives a family
$\mathcal R_J$ of at most
\[
 M_k=\bigl\lceil(1+k\ln 8)(4/3)^k\bigr\rceil
\]
choices covering all $8^k$ tuples. For $J=\varnothing$, take just
the empty tuple. For each $J$, define
\[
 A_J=\sum_{r\in\mathcal R_J}\prod_{j\in J} C_{r_j}(z_j),
 \qquad A_{\varnothing}=1 .
\]
For a fixed input, let $N_J$ denote the number of $r\in\mathcal R_J$
such that $E_{r_j}(z_j)=1$ for every $j\in J$.
Since $C_r(w)=h(w)E_r(w)$ for every $w\in\bits^4$ and $r\in[4]$,
we have
\[
  A_J
  =\Bigl(\prod_{j\in J}h(z_j)\Bigr)
   \sum_{r\in\mathcal R_J}\prod_{j\in J}E_{r_j}(z_j)
  =N_J\prod_{j\in J}h(z_j).
\]
If any block in $J$ has even weight, then $N_J=0$ and hence $A_J=0$.
Otherwise, by the covering property of $\mathcal R_J$, we have
\[
  1\leq N_J=|A_J|\leq M_{|J|}.
\]

\medskip\noindent\textit{Selecting the correct set.}
The circuit does not need to test which blocks are exceptional.
Instead we will make the correct choice of $J$ dominate all the others.
Let $\phi(t)=\operatorname{Re}(\ii^t)$, whose values on successive
residue classes modulo four are $1,0,-1,0$. For each input consider
the polynomial
\begin{equation}\label{eq:poly}
 P(X)=\sum_{J\subseteq[m]} X^{|J|} A_J\,
              \phi\Bigl(\sum_{j\notin J}L(z_j)\Bigr).
\end{equation}
\pagebreak[3]
Let $J_*$ be the set of exceptional blocks on this input and put
$d=|J_*|$. If $J\not\subseteq J_*$ then $A_J=0$. Hence $P$ has degree at
most $d$, and the only possible contribution to the coefficient of
$X^d$ comes from $J=J_*$. Since every block outside $J_*$ has
even weight, it follows from~\eqref{eq:phase} that
\[
\begin{aligned}
 \bigl[X^d\bigr]P(X)
 &= A_{J_*}\operatorname{Re}
    \Bigl(\prod_{j\notin J_*}\ii^{L(z_j)}\Bigr)\\
 &= A_{J_*}\prod_{j\notin J_*}h(z_j)\\
 &= N_{J_*}\prod_{j=1}^m h(z_j)\\
 &= N_{J_*}H_n.
\end{aligned}
\]
Since $N_{J_*}\geq1$, the leading coefficient of $P(X)$ has
the desired sign and its absolute value is at least one.

We can make this leading coefficient determine the sign with one
choice of evaluation point for all inputs. Set
\[
 M=\sum_{k=0}^m\binom{m}{k}M_k,\qquad D=M+1.
\]
For $d\ge1$, the lower-degree terms of~\eqref{eq:poly} at $D$ have total absolute
contribution at most $MD^{d-1}<D^d$, since $|A_J|\le M_{|J|}$
and $|\phi|\le1$. For $d=0$ only the constant term survives.
Hence $H_n P(D)>0$ for every input.

\medskip\noindent\textit{Counting gates.}
We now construct a $\TT$ circuit that computes $[P(D)<0]$.
For each $J\subseteq[m]$ and $r\in\mathcal R_J$, define
\[
  E_{J,r}=\prod_{j\in J}E_{r_j}(z_j),
  \qquad
  L_{J,r}=\sum_{j\notin J}L(z_j)+2\sum_{j\in J}z_{j,r_j},
\]
where $z_{j,\ell}$ denotes the $\ell$th bit of $z_j$.
Using the identity
\[
  (-1)^b\phi(t)=\phi(t+2b)
\]
for integers $b$ and $t$, we can rewrite $P(D)$ as
\[
  P(D)=\sum_{J\subseteq[m]}\sum_{r\in\mathcal R_J}
  D^{|J|}E_{J,r}\phi(L_{J,r}).
\]

Observe that $E_{J,r}$ is a conjunction of $\ETHR$ functions
with integer weights and thresholds. Moreover, each block
contributes an integer between $-2$ and $2$ to $L_{J,r}$, and hence
\[
  -2m\leq L_{J,r}\leq 2m.
\]
By the proof of Lemma~\ref{lem:slices}, for each integer
$t\in[-2m,2m]$, there exist two $\THR$ functions $U_{J,r,t}$
and $V_{J,r,t}$ of the original input bits such that
\[
  E_{J,r}[L_{J,r}=t]=U_{J,r,t}-V_{J,r,t}.
\]
It follows that
\[
  P(D)=\sum_{J\subseteq[m]}\sum_{r\in\mathcal R_J}
  \sum_{t=-2m}^{2m} D^{|J|}\phi(t)
  \bigl(U_{J,r,t}-V_{J,r,t}\bigr).
\]

Since $P(D)$ is integer-valued and $H_nP(D)>0$, we have
\[
  \IP_n(x,y)=[P(D)<0]=[-P(D)\geq1].
\]
Thus, a single output threshold gate with threshold $1$ suffices,
and the number of bottom threshold gates is at most
\[
  2(4m+1)\sum_{J\subseteq[m]}|\mathcal R_J|
  \leq 2(4m+1)M.
\]
Since $M_k\leq(2+k\ln 8)(4/3)^k$, we have
\[
\begin{aligned}
  M
  &=\sum_{k=0}^m\binom{m}{k}M_k\\
  &\leq (2+m\ln 8)\sum_{k=0}^m\binom{m}{k}(4/3)^k\\
  &=(2+m\ln 8)(7/3)^m.
\end{aligned}
\]
Consequently, the size of the resulting $\TT$ circuit is
\[
  O\bigl(m^2(7/3)^m\bigr)
  =O\bigl(n^2(7/3)^{n/2}\bigr).
\]

Finally, since $\phi(t)\in\{-1,0,1\}$, every nonzero weight of
the output gate is of the form $\pm D^k$ for some $0\leq k\leq m$.
Since $\log D=O(m)$, each such weight can be represented using
$O(n^2)$ bits.
\end{proof}

\section*{Acknowledgments}
The author would like to thank Xintian Huang for sharing
the results reported in~\cite{huang}.
This work was supported in part by JSPS KAKENHI Grant Number JP25K14984.

\end{document}